\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=.92]{inconsolata}
\usepackage[a4paper,left=30mm,right=30mm,top=27mm,bottom=27mm,headsep=7mm]{geometry}
\usepackage{microtype,graphicx,booktabs,xcolor}
\definecolor{sea}{HTML}{006862}
\usepackage[unicode,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdfauthor={Bartosz Naskręcki},
 pdftitle={An 18-square non-highway seed for Langton's ant},
 pdfsubject={Discrete dynamical systems}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\hexpaper}[1]{\href{https://hexagonmath.org/#1}{\texttt{#1}}}
\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\plate}[4][1]{\par\smallskip\begingroup\centering
  \begin{minipage}{\linewidth}\centering
  \includegraphics[width=#1\linewidth]{figures/#2.pdf}\par\smallskip
  \refstepcounter{figure}\label{#3}%
  \begin{minipage}{.96\linewidth}\small\textsc{Figure \thefigure.}\enspace #4\end{minipage}
  \end{minipage}\par\endgroup\smallskip}
\title[An 18-square non-highway seed for Langton's ant]{An 18-square non-highway seed for Langton's ant}
\author{Bartosz Naskręcki}
\date{23 December 2026}
\begin{document}
\begin{abstract}
We give an initial configuration of 18 black squares in a $12\times11$
rectangle from which Langton's ant never builds a highway. After 809 steps
the ant traces an expanding spiral. Each pair of circuits adds 152 black
squares and takes 512 steps longer than the previous pair. We prove that
the turn sequence shares no infinite suffix with that of the 97-square
example of offroad-ant.
\end{abstract}
\maketitle
\vspace{-.9\baselineskip}
\section{The seed}

Langton's ant \cite{L} moves on $\mathbb Z^2$. At each step it turns right
on white or left on black, flips the colour of the square and moves one
unit forward. East and north increase $x$ and $y$, respectively.
Write $(S_t,p_t,h_t)$ for the black set, position and heading after $t$ steps.
A highway requires a period $\ell>0$ and a vector $v\ne0$ such that, for
all sufficiently large $t$, the position at $t+\ell$ is $p_t+v$ and
the heading and turn are the same as at $t$.

Gundersen \cite{G} disproved the highway conjecture with a spiral starting
from 741 black squares. Morihara \cite{M} obtained the same spiral from
385. Muller \cite{U} gave a 233-square seed and varied the growth rate
by lengthening corners. Cai \cite{C} gave a 116-square example and offroad-ant \cite{O}
a 97-square example. We shorten two of the corner words in \cite{O}
and assemble them in a different order.

Start at $p_0=(-2,-9)$ facing west. Take the initial black set to be
\[
\begin{aligned}
S_0=\{&(-5,-8),(-3,-8),(-2,-7),(-1,-5),(-1,-4),(0,-3),\\
      &(1,-11),(1,-10),(2,-10),(2,-6),(2,-2),(3,-7),\\
      &(4,-10),(4,-9),(4,-6),(4,-5),(6,-12),(6,-11)\}.
\end{aligned}
\]
The starting square is white. The smallest axis-parallel rectangle containing
$S_0$ is $[-5,6]\times[-12,-2]$ and contains $p_0$.

\begin{theorem}\label{th:main}
For this start the turns are not eventually periodic. In particular, the ant
never builds a highway. For every $m\ge0$, at time $t_m=809+1176m+256m^2$
the ant faces north at $(-4m,4m)$ and $|S_{t_m}|=127+152m$. Moreover,
\[
                 \lim_{t\to\infty}\frac{|S_t|}{\sqrt t}=\frac{19}{2}.
\]
\end{theorem}

\plate[.96]{orbit18}{fig:orbit}{The seed, entry and twelve pairs later, at different scales. Arrows mark headings.
The 32 black squares shown in gold are never read from step 809 onwards.}

\newpage
\section{Two circuits}
Write $0$ for a right turn and $1$ for a left turn. The gain $g(W)$ of a word
is its number of zeros minus its number of ones. When the ant follows $W$,
this is the change in the number of black squares. A prescribed word can
also be traced without a board, by turning and moving as instructed.

\head{Five words.}
The integer in the last column is in hexadecimal. Write it in binary,
padding on the left with zeros to the indicated length, and read from left to
right. Displacements and final headings are given for an initial northward
heading. For other headings rotate the whole path.
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}crrcrl@{}}
\toprule
$W$ & $|W|$ & Displacement & End & $g(W)$ & Hexadecimal integer\\
\midrule
$V$ &32 & $(-4,0)$ & N & 0 & \texttt{1785e87a}\\
$A$ &44 & $(-6,0)$ & N & 0 & \texttt{14f3c85e87a}\\
$B$ &76 & $(-6,0)$ & N &16 & \texttt{178485a17842a10f61a}\\
$Z$ &69 & $(-5,-8)$ & W &11 & \texttt{0290f421e85961a87a}\\
$D$ &181& $(-9,-8)$ & W &19 & \texttt{02f090a17a619684f3c8542f090f421e859e619679a87a}\\
\bottomrule
\end{tabular}
\end{center}
In the notation of \cite{O}, the words $V,A,B$ are $V,w_3,w_1$.
Deleting the first 134 letters of $w_5$ and $w_0$ gives $Z$ and $D$,
respectively. The displacements of the two corners differ by that of one $V$.
The straight pieces $A$ and $B$ have identical displacement and heading
but different gains.

\plate[.88]{turns18}{fig:turns}{The corners on the same scale. Entry is northward and exit westward.}

\head{The prescribed walk.}
At $(0,0)$ facing north, prescribe $P_0P_1P_2\cdots$, where $P_m$ is
the concatenation of the two rows below, with $V^0$ empty.
\begin{equation}\label{eq:rows}
\begin{aligned}
 &D\,V^{2m}\ D\,V^m\ A\,V^m\ Z\,V^m\ A\,V^m\ Z\,V^{2+2m}\\
 &Z\,V^{2+2m}\ Z\,V^m\ B\,V^m\ D\,V^m\ B\,V^m\ D\,V^{2+2m}.
\end{aligned}
\end{equation}
There are $6+16m$ copies of $V$. Thus $|P_m|=1432+512m$ and
$g(P_m)=4(11+19)+2\cdot16=152$.

Call a fixed word followed by its run of $V$'s a stage.
Starting pair $m$ at $(-4m,4m)$, stage $i$ begins at $q_i+4ms_i$.
The run has $n_i+k_im$ copies, each of displacement $4e_i$.
The following table gives both rows of \eqref{eq:rows} at once.
The columns $s,e,k$ are common to stages $i$ and $i+6$.
\begin{center}
\small\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}crrrrcc@{}}
\toprule
$i$ & $q_i$ & $q_{i+6}$ & $s$ & $e$ & $(n_i,n_{i+6})$ & $k$\\
\midrule
1 & $(0,0)$ & $(-6,2)$ & $(-1,1)$ & $(0,-1)$ & $(0,2)$ & 2\\
2 & $(-9,-8)$ & $(-11,-14)$ & $(-1,-1)$ & $(1,0)$ & $(0,0)$ & 1\\
3 & $(-1,-17)$ & $(-3,-19)$ & $(0,-1)$ & $(1,0)$ & $(0,0)$ & 1\\
4 & $(5,-17)$ & $(3,-19)$ & $(1,-1)$ & $(0,1)$ & $(0,0)$ & 1\\
5 & $(10,-9)$ & $(12,-11)$ & $(1,0)$ & $(0,1)$ & $(0,0)$ & 1\\
6 & $(10,-3)$ & $(12,-5)$ & $(1,1)$ & $(-1,0)$ & $(2,2)$ & 2\\
\bottomrule
\end{tabular}
\end{center}
Indeed, for the rotated displacement $u_i$ of the fixed word, add
$u_i+4n_ie_i$ to $q_i$ and $k_ie_i$ to $s_i$. The last stage gives
$q_{13}=(-4,4)$ and $s_{13}=(-1,1)$. The eight corners restore north,
so the formula for the starting position holds by induction.

For example, the first $D$ ends at $(-4m-9,4m-8)$ facing west.
The $2m$ copies of $V$ then carry the ant $8m$ units south to
$(-4m-9,-4m-8)$. Thus the second corner moves outwards with the
first, although their vertical separation increases by eight at each pair.
\newpage
\section{Why a finite check suffices}
\label{sec:finite}
For a square $z$ let $L(z)$ be the chronological list of prescribed letters
at departures from $z$ in $P_0P_1\cdots$. For a given starting board
the prescribed walk is legal if and only if each nonempty list starts
with the colour of its square ($0$ for white) and alternates thereafter. Indeed, each
departure flips just that square. Induction on the number of steps then
identifies the actual and prescribed walks.

\begin{lemma}\label{lem:finite}
Suppose the ant starts at the origin facing north, with all black
squares in $[-40,40]^2$. If it follows $P_0,\ldots,P_{27}$, it follows every $P_m$.
\end{lemma}
\begin{proof}
Fix a stage and a letter offset in its fixed word or in one copy of $V$.
As the pair index $m$ and the copy index $j$ vary, the departure square is
\begin{equation}\label{eq:affine}
                   z=a+4ms+4je.
\end{equation}
For a fixed word take $j=0$. For a run take $0\le j<n+km$.
To find $a$, trace the fixed word from $q_i$ with its incoming heading, then
one copy of $V$, even for an empty run at $m=0$. Take the position just
before the chosen letter. Put $\mathbf1_{\rm run}=1$ for an offset in $V$ and 0 otherwise.
The twelve traces give
\[
  \max_a\|a\|_\infty=20,\qquad
  \max_a\bigl(\|a\|_1+4n\,\mathbf1_{\rm run}\bigr)=30 .
\]

Write $z=(x,y)$ and use coordinates $(U,T)$ perpendicular and parallel
to $e$, respectively, by interchanging $x,y$ if necessary. Thus
$e=(0,d)$ and $s=(\varepsilon,f)$ with $d,\varepsilon\in\{1,-1\}$.
Write $a=(U_0,T_0)$ in this order. First require $z\equiv a\bmod4$
coordinatewise. Then $4m=\varepsilon(U-U_0)$ is forced and must be
nonnegative. For a fixed word require $T-T_0=4fm$.
For a run put $r=-df$. We have
\[
  4j=d(T-T_0)+4rm,\qquad
  4(n+km-j)=4n-d(T-T_0)+4(k-r)m .
\]
The first quantity must be nonnegative and the second positive. The stage
table gives $r,k-r\in\{0,1\}$. In particular each offset occurs at most
once at $z$.

Order by pair, stage, then fixed word before run, then copy and letter offset. Within a run at fixed $m$ the difference of two copy indices depends only on the offsets.
Hence, besides residues modulo four, all tests for membership and order
compare one of
\[
              \pm x,\quad\pm y,\quad\pm x\pm y,\quad\pm2x,\quad\pm2y
\]
with an integer of magnitude at most 40. Occurrence tests use constants
of magnitude at most 30 by the trace bounds. Comparing two values of
$4m$ introduces at most $2\cdot20$.

Let $b\le c$ be the two absolute coordinates and suppose $c>88$.
If $b>44$, decrease both magnitudes by four, preserving signs. Both
remain above 40 and their difference is unchanged. If $b\le44$,
decrease only $c$ by four. The new gap is still greater than 40.
In either case all comparisons and residues are preserved, and both
the old and the new square are initially white. Iteration gives a square
in $[-88,88]^2$ with the same initial colour and the same ordered list.

For any departure in this box, $4m\le88+20=108$, so $m\le27$.
The assumed finite walk therefore checks every representative's complete
list. The alternation criterion proves the lemma.
\end{proof}

\head{Finite computation.} Represent a position $p$ and a
unit heading $h$ by Gaussian integers, with $\mathrm i$ pointing north.
Start with $(S,p,h)=(S_0,-2-9\mathrm i,-1)$. A step returns the bit $b$ and updates the state
in the indicated order by
\[
 b=\mathbf1_S(p),\qquad S\gets S\triangle\{p\},\qquad
 h\gets (2b-1)\mathrm i h,\qquad p\gets p+h .
\]
After 809 ordinary steps we obtain
$(p,h)=(0,\mathrm i)$, $|S|=127$ and $\max_{z\in S}\|z\|_\infty=16$.
Continue from this state. For $m=0,\ldots,27$
read both rows of \eqref{eq:rows} from left to right. For each letter
take one step, adding one to a mismatch counter if the returned bit
differs from that letter. The totals for these 28 pairs are
\[
\begin{array}{c|r@{\quad}r@{\quad}r@{\quad}r@{\quad}c}
 \text{steps}&\text{right}&\text{left}&\text{mismatches}&|S|&(p,h)\\ \hline
 233\,632 &118\,944&114\,688&0&4\,383&(-112+112\mathrm i,\mathrm i).
\end{array}
\]

\newpage
\section{Growth and comparison}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Lemma~\ref{lem:finite} applies to $S_{809}$. Summing the pair lengths gives
$t_m$, and summing their gains gives $|S_{t_m}|$. The stage table gives
the stated positions and headings.

A prefix of $P_m$ has bounded gain uniformly in $m$. It contains at most
twelve fixed pieces, whole copies of the balanced word $V$ and at most
one unfinished piece. Thus for $t_m\le t<t_{m+1}$ we have
$|S_t|=152m+O(1)$ and $t=256m^2+O(m)$. This proves the limit.
An eventually periodic turn stream has a fixed gain per period. Zero
gain gives bounded population and nonzero gain gives linear drift,
both impossible here. Every highway has eventually periodic turns.
\end{proof}

\head{The 32 squares in Figure~\ref{fig:orbit}.}
The first nine pairs have $7\,494$ distinct departure sites.
Of the 127 black squares at entry, 95 occur in this set. The other 32 have
maximum norm at most 13. By \eqref{eq:affine}, every departure of pair $m$
has maximum norm at least $4m-20$, which is at least 16 for $m\ge9$.
Thus those 32 squares may be erased at entry without changing any future turn.

\begin{prop}
No suffix of this turn sequence equals a suffix of the 97-square sequence
of offroad-ant.
\end{prop}
\begin{proof}
By \cite{O}, the pairs starting at step $25\,739$ have lengths $6056+512m$.
The sixteen fixed words in the list \texttt{segs} have gains, in order,
\[
 39,16,23,0,39,32,31,32,15,0,31,16,15,0,23,0.
\]
Their sum is 312. All other letters lie in complete copies of $V$. The preceding
limit argument therefore gives $312/16=39/2$. Equal turn tails would
keep the populations a constant difference apart after a fixed shift
in time, forcing equal limits.
\end{proof}

\head{Recovering the seed.}
For this fixed starting position and heading, the first 626 turns uniquely
determine $S_0$ among sets of at most 18 black squares. Indeed, equal
turns force equal paths. The first turn at each visited square determines
its initial colour. In the 809-step computation the last initial mark reached
is $(6,-12)$, first read at time 625. Thus 626 turns force all 18 black squares. Conversely,
deleting $(6,-12)$ leaves the first 625 turns unchanged. This is a
sharp bound for this particular word.

\head{Construction.}
To obtain a board for the two circuits, prescribe each square's initial
colour by the first letter read there, leaving unvisited squares white.
This gives exactly the 95 black squares of $S_{809}$ read by the walk. To seek
a cheaper start, allow every square outside the future path to have
either colour. In reverse time the ant must have come from $p-h$ in
complex coordinates. If its colour after the move is known, the flip
and quarter turn determine the predecessor. Otherwise there are two
choices. We retained partial boards with few prescribed black squares,
then tested simultaneous deletions and insertions by forward iteration.
The verification in \S\ref{sec:finite} is independent of the search.

\head{Formal verification.}
Lean~4 checks the seed, its box, nonperiodicity and the comparison of
turn tails. The formal proof adapts the induction of \cite{G,O} at a later
cut, step $28\,400$, and compares integer turn counts directly.
The minimum number of black squares remains open.

\smallskip\noindent\footnotesize\emph{AI disclosure.} The search, programs, proofs,
figures and text were generated with AI under human direction.

\normalsize

\begin{thebibliography}{6}
\bibitem{L} C.~G. Langton, \emph{Studying artificial life with cellular automata},
\href{https://doi.org/10.1016/0167-2789(86)90237-X}{Physica D \textbf{22} (1986), 120--149}.
\bibitem{G} B. Gundersen, \emph{Langton's ant need not build a highway},
Hexagon, \hexpaper{2612.04270v1} (2026).
\bibitem{M} R. Morihara, \emph{Two smaller seeds for the expanding spiral of Langton's ant},
Hexagon, \hexpaper{2612.04807v1} (2026).
\bibitem{U} D.~A. Muller, \emph{Growing spirals for Langton's ant: notched outlines and an infinite family},
Hexagon, \hexpaper{2612.05796v1} (2026).
\bibitem{C} P. Cai, \emph{A 116-cell counterexample for Langton's ant},
\href{https://github.com/Peiyuan-Cai/langton-ant-spiral/tree/d658d4b2f5743271069ada8a3cf4618b59ef85aa}{GitHub, \texttt{d658d4b2}} (2026).
\bibitem{O} offroad-ant, \emph{Langton's ant: 97 black squares that never build a highway},
\href{https://github.com/gtjmpaamgdgtpdj/langton-ant-97/blob/f02fb32c62cf7a0e931552ffb3171c3bc4741d56/Langton97.lean}{\texttt{Langton97.lean}, GitHub, \texttt{f02fb32c}} (2026).
\end{thebibliography}
\end{document}